\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor,tikz}
\definecolor{inkblue}{RGB}{27,46,135}
\definecolor{rust}{RGB}{155,53,24}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\definecolor{sea}{RGB}{0,95,99}
\definecolor{mist}{RGB}{186,222,217}
\definecolor{umbra}{RGB}{53,72,92}
\definecolor{apricot}{RGB}{251,177,119}
\hypersetup{pdfstartview=FitH}
\newtheorem{theorem}{Theorem}

\title[Copernicus's lunar eclipse rule]{A Lunar Eclipse Error in Copernicus's\\ 484-Year-Old \emph{De Revolutionibus}}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{1 January 2027\qquad DOI\enspace\href{https://doi.org/10.5281/zenodo.25754222}{10.5281/zenodo.25754222}}
\keywords{Lunar eclipses, circular segments, intersection of disks, sharp bounds, Copernicus, Lean 4}
\hypersetup{pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}}
\pdftrailerid{}
\begin{document}
\begin{abstract}
Can a deeper lunar eclipse leave more of the Moon outside the shadow? Read literally, the rule Copernicus printed in 1543 gives precisely that result. We disprove the general rule using the eclipse he observed in Rome in 1500. He reported ten digits and gave no area. At his recommended diameter ratio of $13:5$, subtracting both triangles gives $58.56\%$ of the lunar disk in shadow. The geometric overlap is $86.93\%$. Once the chord passes the lunar centre, one triangle must be added. The omission predates Copernicus. For any shadow larger than the Moon, the maximum error is $1/\pi$ of the disk. Three distinct depths can give the same answer. We prove both results in Lean~4.
\end{abstract}
\maketitle
\vspace{-10pt}
\raggedbottom
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}

\section{The counterexample}
Let the shadow be $13/5$ times as wide as the Moon. As the depth of an eclipse increases from eight to nine twelfths of the lunar diameter, the area in shadow rises from $67.02\%$ to $77.33\%$. The rule in \emph{De revolutionibus} IV.32 gives $58.36\%$, then $57.96\%$. Why does the answer go down?

Copernicus says many favour measuring eclipses by area and refers to fuller accounts by others \cite[ff.~132v--133r]{C}. On f.~133r he writes (abbreviations expanded), \emph{“Cum igitur utraque triangula, ab utrisque suis sectoribus dirempta fuerint, remanebunt segmenta circulorum”} (“When both triangles have been taken from their respective sectors, the segments of the circles will remain”).

He states no depth limit. We take the two arcs bounding the overlap and treat both triangle areas as nonnegative. We follow the Zellers \cite[pp.~275--276]{Z} in reading $KE$ for $KG$ and $AGC$ for $AFC$. Neither change affects the subtraction.

\par\vspace{1.1\baselineskip}\noindent\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1.33cm,y=1.33cm,font=\small,line cap=round]
\foreach \shift/\dd/\lab/\off in {0/3.1/{Subtract}/right,5.95/1.933333333/{Add}/left}{
\begin{scope}[shift={(\shift,0)}]
\pgfmathsetmacro{\xx}{(\dd*\dd+2.6*2.6-1)/(2*\dd)}
\pgfmathsetmacro{\yy}{\dd-\xx}
\pgfmathsetmacro{\hh}{sqrt(1-\yy*\yy)}
\coordinate (E) at (0,0);\coordinate (I) at (\dd,0);
\coordinate (A) at (\xx,\hh);\coordinate (C) at (\xx,-\hh);\coordinate (K) at (\xx,0);
\begin{scope}
\clip (-.38,-1.20) rectangle (4.28,1.20);
\fill[sea!5] (E) circle (2.6);
\fill[white] (I) circle (1);
\begin{scope}\clip (I) circle (1);\fill[mist] (E) circle (2.6);\end{scope}
\draw[sea,thick] (E) circle (2.6);
\draw[umbra,thick] (I) circle (1);
\end{scope}
\draw[umbra] (A)--(E)--(C);
\filldraw[fill=apricot,draw=rust,thick] (A)--(I)--(C)--cycle;
\draw[umbra,densely dashed] (0,0)--(\dd+1,0);
\foreach \n/\pos in {E/above left,K/below left,I/above \off}
{\fill[umbra] (\n) circle (1.1pt) node[\pos,inner sep=2.8pt] {$\n$};}
\fill[umbra] (A) circle (1.1pt) (C) circle (1.1pt);
\node[inner sep=0pt] at ([xshift=6.5pt,yshift=11.5pt]A) {$A$};
\node[inner sep=0pt] at ([xshift=6.5pt,yshift=-11.5pt]C) {$C$};
\node[font=\small\sffamily,text=rust] at (2.0,-1.56) {\lab\ $\triangle AIC$};
\end{scope}}
\end{tikzpicture}

\par\vspace{1.0\baselineskip}\parbox{.94\linewidth}{\small\textsc{Figure 1.} The shadow is centred at $E$ and the Moon at $I$. At three digits (left) the lunar sector includes the orange triangle. At ten digits (right) the major lunar sector leaves the triangle out.}
\end{minipage}\par\vspace{1.15\baselineskip}

\noindent Let $R>r>0$ be the shadow and lunar radii, with $R-r<d=EI<R+r$. Measure from $E$ towards $I$. The chord $AC$ meets the line $EI$ at $K$. Put $x=EK$, $y=d-x$ and $h=AK$. Then
\begin{equation}\label{coords}
 x=\frac{d^2+R^2-r^2}{2d},\qquad y=\frac{d^2+r^2-R^2}{2d},\qquad
 h=\sqrt{r^2-y^2}=\sqrt{R^2-x^2}.
\end{equation}
Here $x,h>0$. The length $KI$ is $\lvert y\rvert$. Its directed value from $K$ to $I$ is $y$. Using this signed value repairs the rule once $K$ passes $I$.
\newpage
\section{The sign and the sharp bound}
For a circle of radius $s$ let $F_s(z)$ be the area cut off on the side $u\ge z$ of the line $u=z$, with the origin at the centre. For $-s\le z\le s$,
\begin{equation}\label{cap}
 F_s(z)=\int_z^s 2\sqrt{s^2-u^2}\,du
 =s^2\arccos(z/s)-z\sqrt{s^2-z^2}.
\end{equation}
The formula follows by differentiation and $F_s(s)=0$. Since $\arccos$ takes values in $[0,\pi]$, a negative $z$ gives a major sector and adds the triangle.

At coordinate $u$ the squared half-widths of the disks differ by
\[
 (R^2-u^2)-[r^2-(d-u)^2]=2d(x-u).
\] Thus the Moon bounds the overlap for $u\le x$ and the shadow for $u\ge x$. Reflecting the first piece about the lunar centre gives the true area $T=F_R(x)+F_r(y)$. Write
\[
 S=R^2\arccos(x/R)+r^2\arccos(y/r).
\]
The two triangle areas are $hx$ and $h|y|$. Subtracting both from the sector sum $S$ gives the printed rule $B$. Since $x+y=d$, we obtain
\begin{equation}\label{both}
 T=S-hd,\qquad B=S-h(x+|y|),\qquad T-B=h(|y|-y).
\end{equation}

\begin{theorem}\label{loss}
Subtracting both triangles gives the correct area exactly when $d^2\ge R^2-r^2$. For each $R>r>0$ the maximum of $(T-B)/(\pi r^2)$ over all partial eclipses is $1/\pi$, or about $31.83\%$ of the lunar disk.
\end{theorem}
\begin{proof}
By \eqref{both}, $T=B$ exactly when $y\ge0$, or $d^2\ge R^2-r^2$ by \eqref{coords}. Otherwise put $a=-y$. Then
\[
 T-B=2ah=r^2-(a-h)^2\le r^2 .
\]
Take $a=h=r/\sqrt2$, $x=\sqrt{R^2-r^2/2}$ and $d=x-a>0$ since $R>r$. The circles meet at $(x,\pm h)$. As $h>0$, the triangle $EAI$ is nondegenerate, so $R-r<d<R+r$ by the strict triangle inequalities. This partial eclipse attains the bound.
\end{proof}

\section{A ten-digit eclipse}
Each digit measures a twelfth of the diameter, so $R+r-d=rm/6$ at $m$ digits. Copernicus recorded ten digits in Rome on 6~November 1500 \cite[IV.14, f.~116v]{C}. Using his recommended ratio $13:5$ \cite[IV.23, f.~124r]{C}, we obtain
\[
 R=13,\quad r=5,\quad d=\frac{29}{3},\quad x=\frac{2137}{174},\quad y=-\frac{455}{174}.
\]
The loss is twice the orange triangle's area, or $2|y|h/(25\pi)$ of the disk.
\par\vspace{1.05\baselineskip}\noindent\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.87cm,y=.87cm,font=\small,line cap=round]
\pgfmathsetmacro{\rr}{2.05}
\pgfmathsetmacro{\RR}{2.05*13/5}
\pgfmathsetmacro{\dd}{2.05*29/15}
\pgfmathsetmacro{\yy}{-2.05*91/174}
\pgfmathsetmacro{\hh}{sqrt(\rr*\rr-\yy*\yy)}
\coordinate (E) at (0,\dd);\coordinate (I) at (0,0);
\coordinate (A) at (-\hh,\yy);\coordinate (C) at (\hh,\yy);
\coordinate (K) at (0,\yy);
\begin{scope}\clip (I) circle (\rr);
\fill[umbra] (E) circle (\RR);
\draw[sea,thick] (E) circle (\RR);
\end{scope}
\draw[umbra,thick] (I) circle (\rr);
\node[white,font=\footnotesize\sffamily] at (0,1.48) {North};
\node[white,font=\normalsize] at (0,.15) {$86.93\%$};
\node[white,font=\footnotesize\sffamily] at (0,-.30) {in shadow};
\draw[thin,gray] (-2.57,2.05)--(0,2.05) (-2.57,-1.366667)--(-1.58,-1.366667);
\draw[<->,umbra] (-2.45,2.05)--(-2.45,-1.366667) node[midway,left,font=\footnotesize\sffamily,rotate=90,anchor=south]{10 digits};
\begin{scope}[xshift=7.015cm]
\coordinate (E) at (0,\dd);\coordinate (I) at (0,0);\coordinate (A) at (-\hh,\yy);\coordinate (C) at (\hh,\yy);\coordinate (K) at (0,\yy);
\begin{scope}\clip (I) circle (\rr);\fill[mist] (E) circle (\RR);
\draw[sea,thick] (E) circle (\RR);\end{scope}
\draw[umbra,thick] (I) circle (\rr);
\fill[apricot] (A)--(I)--(C)--cycle;
\draw[umbra,dashed] (0,2.23)--(0,-1.36667);
\draw[umbra] (A)--(-.59,2.25) (C)--(.59,2.25);
\draw[rust,thick] (A)--(I)--(C)--cycle;
\foreach \n/\pos in {A/below left,C/below right,K/above right,I/above right}
{\fill[umbra] (\n) circle (1.25pt) node[\pos,inner sep=2.5pt] {$\n$};}
\node[below left,inner sep=2pt] at (0,2.05) {$G$};
\node[below] at (0,-1.36667) {$D$};
\node[above] at (0,2.29) {towards $E$};
\end{scope}
\node[font=\small\sffamily,text=umbra] at (0,-2.53) {Rome, 6 November 1500};
\node[font=\small\sffamily,text=rust] at (6.1,-2.53) {Add $\triangle AIC$};
\end{tikzpicture}

\par\vspace{1.0\baselineskip}\parbox{.93\linewidth}{\small\textsc{Figure 2.} The ten-digit case, drawn to scale. The shadow covers the Moon from the north. Since $K$ lies below $I$, the major sector through $G$ omits the orange triangle.}
\end{minipage}
\newpage
\section{Three depths, one answer}
\begin{theorem}\label{branches}
For every $R>r>0$ the true area increases strictly with depth. Put $\Delta=R^2-r^2$, $c=\Delta/\sqrt{R^2+r^2}$ and $b=\sqrt{\Delta}$. Exactly three distinct depths give the same area $t$ under the printed rule if and only if
\[
 B(c)<t<B(b).
\]
Both bounds are positive. No value occurs more than three times.
\end{theorem}
\begin{proof}
Use separation $d$, which decreases with depth. Then $R-r<c<b<R+r$. By \eqref{coords}, $x'=y/d$ and $y'=x/d$, so \eqref{cap} gives $T'=-2h$. For $d\ge b$ we have $B=T$. For $d<b$ we have $B=T+2yh$, whence
\[
 B'=\frac{-2y}{dh}(h^2+xy),\qquad
 2d^2(h^2+xy)=(R^2+r^2)d^2-\Delta^2.
\]
Since $-2y/(dh)>0$ here, $B$ decreases on $(R-r,c)$, increases on $(c,b)$ and decreases on $(b,R+r)$. 
At the two contacts the limiting values are $\pi r^2$ and $0$, respectively. Since $T(c)>T(b)=F_R(b)+\pi r^2/2>\pi r^2/2$, Theorem~\ref{loss} gives
\[
 B(c)>(\pi/2-1)r^2>0.
\]
Also $B(b)=T(b)<\pi r^2$. Thus each of the three intervals contributes one solution precisely for levels strictly between $B(c)$ and $B(b)$. At either boundary two solutions coalesce. Beyond these bounds at most one remains.
\end{proof}

\medskip\noindent\emph{Example.} At $13:5$, $B$ decreases as the depth rises from $7.2$ to $6(18-144/\sqrt{194})/5\simeq9.194$ digits. At $7.2$ and $10$ digits, $B/(\pi r^2)$ rounds to $58.56\%$ in both cases.

\par\vspace{.75\baselineskip}\noindent\begin{minipage}{\linewidth}\centering
\renewcommand{\arraystretch}{1.05}\begin{tabular}{@{}rcccc@{}}\toprule
Digits & Printed rule $B$ & Overlap $T$ & Loss (percentage points) & Bianchini \cite{J}\\\midrule
8 & $58.36\%$ & $67.02\%$ & $8.66$ & $66.7\%$\\
9 & $57.96\%$ & $77.33\%$ & $19.38$ & $76.4\%$\\
10 & $58.56\%$ & $86.93\%$ & $28.38$ & $86.1\%$\\\bottomrule
\end{tabular}
\par\vspace{4pt}{\footnotesize Each column is rounded independently. The last column is a historical comparison.}
\end{minipage}\par\vspace{.85\baselineskip}
\noindent Continuity and Theorem~\ref{branches} give one crossing of $58\%$ by $B/(\pi r^2)$ in each of $(0,8)$, $(8,9)$ and $(9,10)$.

\par\vspace{1.0\baselineskip}\noindent\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=3.65cm,y=1.95cm,font=\footnotesize\sffamily]
\begin{scope}[shift={(-6.9,-57.7)}]
\foreach \y in {58,58.5,59}{\draw[gray!32] (6.9,\y)--(10.2,\y);\node[left] at (6.9,\y) {\y\%};}
\foreach \x in {7,8,9,10}{\draw[gray!25] (\x,57.7)--(\x,59.16);\node[below] at (\x,57.7) {\x};}
\begin{scope}\clip (6.9,57.7) rectangle (10.2,59.16);
\draw[sea,line width=1.05pt] plot coordinates {(6.9000,55.37399) (6.9200,55.58596) (6.9400,55.79795) (6.9600,56.00998) (6.9800,56.22203) (7.0000,56.43411) (7.0200,56.64621) (7.0400,56.85833) (7.0600,57.07047) (7.0800,57.28263) (7.1000,57.49480) (7.1200,57.70699) (7.1400,57.91918) (7.1600,58.13138) (7.1800,58.34358) (7.2000,58.55579) (7.2200,58.76799) (7.2400,58.98020) (7.2600,59.19240) (7.2800,59.40459) (7.3000,59.61677) (7.3200,59.82894) (7.3400,60.04110) (7.3600,60.25324) (7.3800,60.46536) (7.4000,60.67746) (7.4200,60.88953) (7.4400,61.10158) (7.4600,61.31360) (7.4800,61.52558) (7.5000,61.73754) (7.5200,61.94945) (7.5400,62.16133) (7.5600,62.37317) (7.5800,62.58496) (7.6000,62.79671) (7.6200,63.00840) (7.6400,63.22004) (7.6600,63.43163) (7.6800,63.64317) (7.7000,63.85464) (7.7200,64.06605) (7.7400,64.27739) (7.7600,64.48867) (7.7800,64.69988) (7.8000,64.91101) (7.8200,65.12207) (7.8400,65.33305) (7.8600,65.54395) (7.8800,65.75476) (7.9000,65.96549) (7.9200,66.17612) (7.9400,66.38667) (7.9600,66.59712) (7.9800,66.80747) (8.0000,67.01772) (8.0200,67.22786) (8.0400,67.43790) (8.0600,67.64783) (8.0800,67.85765) (8.1000,68.06735) (8.1200,68.27693) (8.1400,68.48639) (8.1600,68.69573) (8.1800,68.90493) (8.2000,69.11401) (8.2200,69.32296) (8.2400,69.53176) (8.2600,69.74043) (8.2800,69.94895) (8.3000,70.15733) (8.3200,70.36556) (8.3400,70.57363) (8.3600,70.78155) (8.3800,70.98931) (8.4000,71.19691) (8.4200,71.40435) (8.4400,71.61161) (8.4600,71.81870) (8.4800,72.02562) (8.5000,72.23235) (8.5200,72.43891) (8.5400,72.64528) (8.5600,72.85146) (8.5800,73.05744) (8.6000,73.26323) (8.6200,73.46882) (8.6400,73.67421) (8.6600,73.87939) (8.6800,74.08436) (8.7000,74.28912) (8.7200,74.49365) (8.7400,74.69797) (8.7600,74.90206) (8.7800,75.10592) (8.8000,75.30955) (8.8200,75.51294) (8.8400,75.71609) (8.8600,75.91900) (8.8800,76.12166) (8.9000,76.32406) (8.9200,76.52621) (8.9400,76.72810) (8.9600,76.92972) (8.9800,77.13108) (9.0000,77.33216) (9.0200,77.53297) (9.0400,77.73350) (9.0600,77.93374) (9.0800,78.13369) (9.1000,78.33334) (9.1200,78.53270) (9.1400,78.73176) (9.1600,78.93051) (9.1800,79.12894) (9.2000,79.32706) (9.2200,79.52486) (9.2400,79.72234) (9.2600,79.91948) (9.2800,80.11629) (9.3000,80.31276) (9.3200,80.50889) (9.3400,80.70466) (9.3600,80.90009) (9.3800,81.09515) (9.4000,81.28985) (9.4200,81.48418) (9.4400,81.67814) (9.4600,81.87171) (9.4800,82.06491) (9.5000,82.25771) (9.5200,82.45012) (9.5400,82.64212) (9.5600,82.83372) (9.5800,83.02491) (9.6000,83.21568) (9.6200,83.40603) (9.6400,83.59595) (9.6600,83.78544) (9.6800,83.97448) (9.7000,84.16308) (9.7200,84.35123) (9.7400,84.53892) (9.7600,84.72614) (9.7800,84.91290) (9.8000,85.09918) (9.8200,85.28497) (9.8400,85.47028) (9.8600,85.65508) (9.8800,85.83939) (9.9000,86.02319) (9.9200,86.20647) (9.9400,86.38923) (9.9600,86.57145) (9.9800,86.75315) (10.0000,86.93429) (10.0200,87.11489) (10.0400,87.29492) (10.0600,87.47439) (10.0800,87.65329) (10.1000,87.83161) (10.1200,88.00933) (10.1400,88.18646) (10.1600,88.36298) (10.1800,88.53889) (10.2000,88.71418)};
\draw[rust,line width=1.05pt] plot coordinates {(6.9000,55.37399) (6.9200,55.58596) (6.9400,55.79795) (6.9600,56.00998) (6.9800,56.22203) (7.0000,56.43411) (7.0200,56.64621) (7.0400,56.85833) (7.0600,57.07047) (7.0800,57.28263) (7.1000,57.49480) (7.1200,57.70699) (7.1400,57.91918) (7.1600,58.13138) (7.1800,58.34358) (7.2000,58.55579) (7.2200,58.55564) (7.2400,58.55520) (7.2600,58.55448) (7.2800,58.55347) (7.3000,58.55218) (7.3200,58.55061) (7.3400,58.54877) (7.3600,58.54666) (7.3800,58.54429) (7.4000,58.54165) (7.4200,58.53876) (7.4400,58.53561) (7.4600,58.53221) (7.4800,58.52857) (7.5000,58.52469) (7.5200,58.52057) (7.5400,58.51621) (7.5600,58.51163) (7.5800,58.50682) (7.6000,58.50180) (7.6200,58.49655) (7.6400,58.49110) (7.6600,58.48544) (7.6800,58.47958) (7.7000,58.47353) (7.7200,58.46728) (7.7400,58.46084) (7.7600,58.45422) (7.7800,58.44743) (7.8000,58.44046) (7.8200,58.43332) (7.8400,58.42603) (7.8600,58.41858) (7.8800,58.41097) (7.9000,58.40322) (7.9200,58.39534) (7.9400,58.38731) (7.9600,58.37916) (7.9800,58.37089) (8.0000,58.36250) (8.0200,58.35399) (8.0400,58.34539) (8.0600,58.33668) (8.0800,58.32788) (8.1000,58.31900) (8.1200,58.31003) (8.1400,58.30099) (8.1600,58.29189) (8.1800,58.28272) (8.2000,58.27351) (8.2200,58.26424) (8.2400,58.25494) (8.2600,58.24561) (8.2800,58.23625) (8.3000,58.22687) (8.3200,58.21749) (8.3400,58.20810) (8.3600,58.19871) (8.3800,58.18935) (8.4000,58.18000) (8.4200,58.17068) (8.4400,58.16140) (8.4600,58.15217) (8.4800,58.14299) (8.5000,58.13388) (8.5200,58.12483) (8.5400,58.11587) (8.5600,58.10700) (8.5800,58.09823) (8.6000,58.08957) (8.6200,58.08102) (8.6400,58.07261) (8.6600,58.06433) (8.6800,58.05621) (8.7000,58.04824) (8.7200,58.04044) (8.7400,58.03282) (8.7600,58.02539) (8.7800,58.01816) (8.8000,58.01114) (8.8200,58.00435) (8.8400,57.99779) (8.8600,57.99148) (8.8800,57.98543) (8.9000,57.97965) (8.9200,57.97416) (8.9400,57.96896) (8.9600,57.96407) (8.9800,57.95950) (9.0000,57.95527) (9.0200,57.95138) (9.0400,57.94786) (9.0600,57.94472) (9.0800,57.94197) (9.1000,57.93962) (9.1200,57.93769) (9.1400,57.93620) (9.1600,57.93516) (9.1800,57.93459) (9.2000,57.93450) (9.2200,57.93491) (9.2400,57.93584) (9.2600,57.93729) (9.2800,57.93930) (9.3000,57.94187) (9.3200,57.94503) (9.3400,57.94880) (9.3600,57.95318) (9.3800,57.95821) (9.4000,57.96389) (9.4200,57.97026) (9.4400,57.97733) (9.4600,57.98511) (9.4800,57.99364) (9.5000,58.00293) (9.5200,58.01301) (9.5400,58.02390) (9.5600,58.03561) (9.5800,58.04818) (9.6000,58.06162) (9.6200,58.07597) (9.6400,58.09124) (9.6600,58.10746) (9.6800,58.12466) (9.7000,58.14287) (9.7200,58.16210) (9.7400,58.18239) (9.7600,58.20377) (9.7800,58.22626) (9.8000,58.24989) (9.8200,58.27470) (9.8400,58.30071) (9.8600,58.32796) (9.8800,58.35647) (9.9000,58.38629) (9.9200,58.41744) (9.9400,58.44996) (9.9600,58.48388) (9.9800,58.51924) (10.0000,58.55608) (10.0200,58.59444) (10.0400,58.63434) (10.0600,58.67584) (10.0800,58.71898) (10.1000,58.76379) (10.1200,58.81032) (10.1400,58.85860) (10.1600,58.90870) (10.1800,58.96065) (10.2000,59.01450)};
\filldraw[fill=rust,draw=white,line width=.35pt] (7.1476177,58) circle (1.9pt);
\filldraw[fill=rust,draw=white,line width=.35pt] (8.8331803,58) circle (1.9pt);
\filldraw[fill=rust,draw=white,line width=.35pt] (9.4938617,58) circle (1.9pt);
\draw[densely dashed,umbra] (6.9,58)--(10.2,58);
\end{scope}
\node[text=sea,anchor=west] at (7.34,58.99) {True area};
\node[text=rust] at (8.68,58.53) {Subtract both triangles};
\node at (8.55,57.33) {Diameter covered (digits)};
\end{scope}
\end{tikzpicture}

\par\vspace{1.05\baselineskip}\parbox{.97\linewidth}{\small\textsc{Figure 3.} The curves agree up to $7.2$ digits. The dashed line meets $B/(\pi r^2)$ three times.}
\end{minipage}\par\vspace{1.0\baselineskip}

\noindent\textbf{The missing case.} Both subtractions work in Ptolemy's three-digit example \cite{P}. The medieval \emph{Almagesti minor} \cite[VI.22]{M} subtracts both triangles. The \emph{Epitome} of 1496 \cite[VI.27]{R} subtracts the first and says \emph{similiter} for the second. Neither treats the major lunar segment. Copernicus repeats this omission. At eight, nine and ten digits, Bianchini \cite{J} and the Latin \emph{Almagest} \cite{PG} agree. Their lunar areas of $8$, $9\tfrac16$ and $10\tfrac13$ digits out of twelve each lie within one percentage point of the overlap at $13:5$.

\medskip\noindent{\small\textbf{Verification.} The supplement proves (2), both theorems and the bounds for $B$, $T$ and $T-B$ in Lean~4.28.0.}
\newpage
\section*{Illustration of the ten-digit example}
\noindent The rule leaves $41.44\%$ of the disk outside the shadow. The reconstruction leaves $13.07\%$.

\par\vspace{1.1\baselineskip}\noindent\begin{minipage}{\linewidth}\centering
\resizebox{.75\linewidth}{!}{\begin{tikzpicture}[x=1pt,y=1pt]
\foreach \base/\offset/\lab in {
  215/37.439927624/{(a) Result of the printed rule\qquad $58.56\%$ in shadow},
  0/30.16/{(b) Reconstruction from the reported ten digits\qquad $86.93\%$ in shadow}}{
  \begin{scope}[shift={(0,\base)}]
    \node[anchor=south west,inner sep=0pt,outer sep=0pt] at (0,0) {\includegraphics[width=462pt]{RomeEngraving.png}};
    \begin{scope}[shift={(387,146)}]
      \begin{scope}
        \clip (0,0) circle[radius=15.6pt];
        \node[inner sep=0pt] at (0,0) {\includegraphics[width=33.38pt]{Moon.png}};
        \begin{scope}
          \clip (0,\offset) circle[radius=40.56pt];
          \fill[black,opacity=.76] (-16,-16) rectangle (16,16);
        \end{scope}
      \end{scope}
      \draw[white!42!black,line width=.18pt] (0,0) circle[radius=15.6pt];
    \end{scope}
    \node[anchor=south,font=\large] at (231,189) {\lab};
  \end{scope}
}
\end{tikzpicture}}

\par\vspace{1.0\baselineskip}\parbox{.94\linewidth}{\small\textsc{Figure 4.} Copernicus reported only the depth. In (a) we move the shadow to match the area given by the rule. In (b) the depth is ten digits at $13:5$. The scene and lunar texture are new illustrations inspired by \cite{Fi,G,MC}.}
\end{minipage}\par\vspace{1.1\baselineskip}

\noindent\begin{minipage}{\linewidth}{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text and images. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}\end{minipage}

\end{document}